\documentclass[12pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Triangles with Coprime Vertices in the Regular N-gon: An Equidistribution Theorem},pdfauthor={Murtadha A. Sultan}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathcal{T}}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\round}{round}

\title{Triangles with Coprime Vertices in the Regular $N$-gon:\\ An Equidistribution Theorem}
\author{Murtadha A. Sultan\\[2pt]
{\small\itshape Independent researcher, Baghdad, Iraq}\\
{\small\texttt{malakmg00192@gmail.com}}\\
{\small ORCID 0009-0007-0350-4684}}
\date{31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Consider the triangles whose three vertices are vertices $k$ of the regular $N$-gon with $\gcd(k,N)=1$. We prove that, among $N$ with $\varphi(N)\ge 3$, these triangles are equidistributed among their congruence classes, meaning that every class that occurs contains the same number of triangles, if and only if $N\in\{5,8,10,12,24\}$. The proof rests on an exact product formula for the number of triangles in each class, obtained from the Chinese remainder theorem, which reduces the question to which arc lengths are divisible by each prime dividing $N$. A prime factor $q\ge 7$, or a square part $N/\rad(N)\ge 6$, always yields a scalene class with exactly twice as many triangles as an isosceles class, and the remaining finite set of $N$ is settled directly. We also give a closed form for the number of classes (OEIS A403409), and we note that the five exceptional values coincide with the known terms of OEIS A087280, which arises from Erd\H{o}s Problem 647; no connection between the two problems is known.
\end{abstract}



\section{Introduction}

Label the vertices of the regular $N$-gon by the residues $0,1,\dots,N-1$, as the hours of an $N$-hour clock. The vertices $k$ with $\gcd(k,N)=1$, the \emph{totatives} of $N$, carry all primes that do not divide $N$. Any three of them span a triangle, and we ask how these triangles are spread over the possible shapes.

Two clocks suggest the question. On the $12$-hour clock the totatives $1,5,7,11$ form a rectangle, and all four of their triangles are congruent $30$--$60$--$90$ triangles. On the $24$-hour clock the eight totatives give $\binom{8}{3}=56$ triangles in $7$ congruence classes, and each class contains exactly $8$ of them. We ask for which $N$ this balance holds.

\medskip\noindent{\bf Prior work.} The vertices of a regular $n$-gon determine $\round(n^2/12)$ congruence classes of triangles, one for each partition of $n$ into three positive parts \cite{ELMP}; this is sequence A069905 in \cite{OEIS}. Counting residues $s$ for which $s$, $s+a$, and $s+a+b$ are all coprime to $n$ is a special case of the generalized Euler functions that go back to Schemmel \cite{Dickson}; for recent generalizations see \cite{CT}. The divisors of $24$ are characterized by the property that every unit $m$ satisfies $m^2\equiv 1\pmod n$ \cite{Chebolu}. We have not found Theorem~\ref{thm:main} below, or the sequence of Section~\ref{sec:remarks}, in the literature.

\medskip\noindent{\bf Results.} Theorem~\ref{thm:main} states that the totative triangles of the $N$-gon are equidistributed among their classes exactly for $N=5$, $8$, $10$, $12$, and $24$. Proposition~\ref{prop:closed} gives a closed form for the number of classes. Section~\ref{sec:lemmas} gives the counting lemmas, Section~\ref{sec:proof} the proof, Section~\ref{sec:remarks} remarks on the case $N=24$, on the number of classes, and on Erd\H{o}s Problem 647, and Section~\ref{sec:computer} the computer verification.

\section{Definitions and Main Theorem}

Let $N\ge 3$. Identify the vertices of the regular $N$-gon with $\Z_N$ and put
\[
U_N=\{x\in\Z_N : \gcd(x,N)=1\},\qquad |U_N|=\varphi(N).
\]
Let $\T_N$ be the set of $3$-element subsets of $U_N$; we call its elements \emph{totative triangles}.

For a triangle $\Delta=\{x,y,z\}$ with representatives $0\le x<y<z<N$, its \emph{class} is the multiset of arc lengths
\[
\sigma(\Delta)=\{\,y-x,\ z-y,\ N-z+x\,\},
\]
a partition of $N$ into three positive parts. Two triangles on the vertices of the $N$-gon are congruent if and only if they have the same class \cite{ELMP}. For a partition $\lambda$ of $N$ into three positive parts put
\[
c_N(\lambda)=\#\{\Delta\in\T_N : \sigma(\Delta)=\lambda\},\qquad
\Lambda_N=\{\lambda : c_N(\lambda)>0\}.
\]
We call $\lambda$ \emph{scalene}, \emph{isosceles}, or \emph{equilateral} according as its three parts are distinct, exactly two are equal, or all three are equal.

\begin{definition}
An integer $N\ge 3$ with $\varphi(N)\ge 3$ is \emph{equidistributed} if $c_N$ is constant on $\Lambda_N$.
\end{definition}

\begin{theorem}\label{thm:main}
Let $N\ge 3$ with $\varphi(N)\ge 3$. Then $N$ is equidistributed if and only if $N\in\{5,8,10,12,24\}$.
\end{theorem}

The condition $\varphi(N)\ge 3$ only excludes $N=3$, $4$, and $6$, for which $\T_N$ is empty.

\section{Counting Lemmas}\label{sec:lemmas}

\begin{lemma}[Local count]\label{lem:local}
For integers $a,b\ge 1$ with $a+b<N$ let
\[
T_N(a,b)=\#\{s\in\Z_N : s,\ s+a,\ s+a+b\in U_N\}.
\]
Then
\[
T_N(a,b)=N\prod_{p\mid N}\Bigl(1-\frac{k_p}{p}\Bigr),
\]
where $k_p$ is the number of distinct residues among $0$, $a$, and $a+b$ modulo $p$.
\end{lemma}

\begin{proof}
A residue is a unit modulo $N$ exactly when no prime $p$ dividing $N$ divides it. So $s$ is counted if and only if, for every $p\mid N$, the residue of $s$ modulo $p$ avoids the $k_p$ residues of $0$, $-a$, and $-a-b$. Write $N=\prod p^{e}$. By the Chinese remainder theorem $\Z_N\cong\prod\Z_{p^{e}}$, and the condition on the component in $\Z_{p^{e}}$ depends only on $s$ modulo $p$, so it has $p^{e-1}(p-k_p)$ solutions there. Multiplying over $p$ gives the formula.
\end{proof}

\begin{proposition}[Divisibility profile]\label{prop:profile}
Let $a,b,c\ge 1$ with $a+b+c=N$, and for a prime $p\mid N$ let $z_p$ be the number of the arcs $a$, $b$, $c$ that are divisible by $p$. Then $z_p\in\{0,1,3\}$, and $k_p=3$, $2$, or $1$ according as $z_p=0$, $1$, or $3$. In particular $T_N(a,b)$ depends only on the class $\lambda=\{a,b,c\}$.
\end{proposition}

\begin{proof}
Two vertices of the triangle $\{0,a,a+b\}$ coincide modulo $p$ exactly when the arc between them is divisible by $p$. Since $a+b+c=N\equiv 0\pmod p$, two arcs divisible by $p$ force the third, so $z_p\ne 2$, and the values of $k_p$ follow.
\end{proof}

We therefore write $T_N(\lambda)$, and we call the vector $(z_p)_{p\mid N}$ the \emph{divisibility profile} of $\lambda$.

\begin{lemma}[Class count]\label{lem:class}
For every partition $\lambda$ of $N$ into three positive parts,
\[
c_N(\lambda)=m(\lambda)\,T_N(\lambda),\qquad
m(\lambda)=\begin{cases}
2 & \text{if $\lambda$ is scalene},\\
1 & \text{if $\lambda$ is isosceles},\\
1/3 & \text{if $\lambda$ is equilateral}.
\end{cases}
\]
\end{lemma}

\begin{proof}
Count pairs $(\Delta,s)$ with $\Delta$ a totative triangle of class $\lambda$ and $s$ a vertex of $\Delta$; there are $3c_N(\lambda)$ of them. Reading the arcs of $\Delta$ counterclockwise from $s$ gives an ordered triple $(\alpha,\beta,\gamma)$ that is a permutation of $\lambda$. Conversely, an ordered permutation $(\alpha,\beta,\gamma)$ of $\lambda$ together with an $s$ satisfying $s,\,s+\alpha,\,s+\alpha+\beta\in U_N$ determines exactly one such pair. For each ordered permutation there are $T_N(\lambda)$ choices of $s$, and $\lambda$ has $6$, $3$, or $1$ distinct permutations. So $3c_N(\lambda)$ equals $6$, $3$, or $1$ times $T_N(\lambda)$.
\end{proof}

\begin{corollary}[Which classes occur]\label{cor:occur}
A partition $\lambda$ lies in $\Lambda_N$ if and only if $k_p<p$ for every $p\mid N$; that is, if $2\mid N$ then all three arcs are even, if $3\mid N$ then at least one arc is divisible by $3$, and primes $p\ge 5$ impose no condition.
\end{corollary}

\begin{corollary}[Witness criterion]\label{cor:witness}
Suppose that $\lambda,\lambda'\in\Lambda_N$ have the same divisibility profile, that $\lambda$ is scalene, and that $\lambda'$ is isosceles. Then $c_N(\lambda)=2c_N(\lambda')>c_N(\lambda')$, so $N$ is not equidistributed.
\end{corollary}

\begin{proof}
The same profile gives $T_N(\lambda)=T_N(\lambda')>0$; apply Lemma~\ref{lem:class}.
\end{proof}

\section{\texorpdfstring{Proof of Theorem \ref{thm:main}}{Proof of Theorem 1}}\label{sec:proof}

Let $r=\rad(N)$ be the product of the distinct primes dividing $N$, and let $L=N/r$. Every prime factor of $L$ divides $r$.

\medskip\noindent{\bf Case 1: $L\ge 6$.} Consider
\[
\lambda=r\,\{1,\ 2,\ L-3\},\qquad \lambda'=r\,\{1,\ 1,\ L-2\}.
\]
Both are partitions of $N$ into positive parts. The class $\lambda$ is scalene because $L-3\ge 3$, and $\lambda'$ is isosceles. Every part is a multiple of $r$, so $z_p=3$ for every $p\mid N$, both profiles agree, and $T_N=N\prod_{p\mid N}(1-1/p)=\varphi(N)>0$. By Corollary~\ref{cor:witness}, $c_N(\lambda)=2\varphi(N)$ and $c_N(\lambda')=\varphi(N)$, so $N$ is not equidistributed.

\medskip\noindent{\bf Case 2: some prime $q\ge 7$ divides $N$.} If $q^2\mid N$, then $q\mid L$, so $L\ge 7$ and Case~1 applies. Otherwise $q$ divides $N$ exactly once; put $D=N/q$, so that $\gcd(D,q)=1$, and consider
\[
\lambda=D\,\{1,\ 2,\ q-3\},\qquad \lambda'=D\,\{1,\ 1,\ q-2\}.
\]
The class $\lambda$ is scalene because $q-3\ge 4$, and $\lambda'$ is isosceles. Every prime $p\mid N$ other than $q$ divides $D$, so $z_p=3$ for both classes. The multipliers $1$, $2$, $q-3$, and $q-2$ lie between $1$ and $q-1$, and $q$ does not divide $D$, so $z_q=0$ for both classes, with factor $1-3/q>0$. The profiles agree and $T_N>0$, so Corollary~\ref{cor:witness} shows that $N$ is not equidistributed.

\medskip\noindent{\bf Case 3: the remaining $N$.} Now every prime factor of $N$ lies in $\{2,3,5\}$ and $L\le 5$. So $r$ divides $30$, $L\in\{1,2,3,4,5\}$, and every prime factor of $L$ divides $r$. This leaves $22$ values of $N\ge 3$, of which $19$ have $\varphi(N)\ge 3$. Lemma~\ref{lem:class} gives $c_N$ for each class directly. Table~\ref{tab:witness} lists, for each such $N$ that is not equidistributed, two occurring classes with different counts.

\begin{table}[ht]
\centering
\begin{tabular}{rll@{\qquad}rll}
\toprule
$N$ & class (count) & class (count) & $N$ & class (count) & class (count)\\
\midrule
9  & $\{3,3,3\}$ (2)  & $\{1,2,6\}$ (6)  & 45  & $\{15,15,15\}$ (8) & $\{1,2,42\}$ (12)\\
15 & $\{1,2,12\}$ (4) & $\{1,5,9\}$ (6)  & 50  & $\{2,2,46\}$ (10)  & $\{2,4,44\}$ (20)\\
18 & $\{6,6,6\}$ (2)  & $\{2,4,12\}$ (6) & 60  & $\{2,4,54\}$ (8)   & $\{2,10,48\}$ (12)\\
20 & $\{2,2,16\}$ (4) & $\{2,4,14\}$ (8) & 75  & $\{1,2,72\}$ (20)  & $\{1,5,69\}$ (30)\\
25 & $\{1,1,23\}$ (10) & $\{1,2,22\}$ (20) & 90 & $\{30,30,30\}$ (8) & $\{2,4,84\}$ (12)\\
30 & $\{2,4,24\}$ (4) & $\{2,10,18\}$ (6) & 120 & $\{2,4,114\}$ (16) & $\{2,10,108\}$ (24)\\
40 & $\{2,2,36\}$ (8) & $\{2,4,34\}$ (16) & 150 & $\{2,4,144\}$ (20) & $\{2,10,138\}$ (30)\\
\bottomrule
\end{tabular}
\caption{Two classes with different counts for each non-equidistributed $N$ of Case 3.}
\label{tab:witness}
\end{table}

The five remaining values are equidistributed. By Corollary~\ref{cor:occur} and Lemma~\ref{lem:class} their occurring classes are those of Table~\ref{tab:equi}.

\begin{table}[ht]
\centering
\begin{tabular}{rlc}
\toprule
$N$ & occurring classes & triangles per class\\
\midrule
5  & $\{1,1,3\}$, $\{1,2,2\}$ & 2\\
8  & $\{2,2,4\}$ & 4\\
10 & $\{2,2,6\}$, $\{2,4,4\}$ & 2\\
12 & $\{2,4,6\}$ & 4\\
24 & $\{2,4,18\}$, $\{2,6,16\}$, $\{2,10,12\}$, $\{4,6,14\}$, & 8\\
   & $\{4,8,12\}$, $\{6,6,12\}$, $\{6,8,10\}$ & \\
\bottomrule
\end{tabular}
\caption{The equidistributed values.}
\label{tab:equi}
\end{table}

Cases 1--3 together cover every $N\ge 3$ with $\varphi(N)\ge 3$, which proves Theorem~\ref{thm:main}. \hfill\qedsymbol

\section{Remarks}\label{sec:remarks}

\subsection{\texorpdfstring{Why $N=24$ Balances}{Why N = 24 Balances}}

For $N=24$ every occurring class has all arcs even, so $z_2=3$ throughout. Each of the six scalene classes has exactly one arc divisible by $3$, so $z_3=1$, $T_{24}=24\cdot\frac12\cdot\frac13=4$, and $c_{24}=2\cdot 4=8$. The single isosceles class $\{6,6,12\}$ has all three arcs divisible by $3$, so $z_3=3$, $T_{24}=24\cdot\frac12\cdot\frac23=8$, and $c_{24}=1\cdot 8=8$. The factor $2$ that doubles scalene classes in Lemma~\ref{lem:class} is matched exactly by the rise of the $3$-factor from $\frac13$ to $\frac23$. A second proof of this case, by a symmetry group of order $8$ and with a Lean~4 formalization, is given in the separate note \cite{Sym}.

\subsection{The Number of Classes}

Let $a(N)=|\Lambda_N|$ be the number of congruence classes of totative triangles, with $a(1)=a(2)=0$. For $N=1,\dots,40$ the values are
\begin{gather*}
0,0,0,0,2,0,4,1,4,2,10,1,14,4,12,5,24,4,30,8,\\
25,10,44,7,52,14,43,16,70,12,80,21,65,24,102,18,114,30,92,33.
\end{gather*}
This is sequence A403409 in \cite{OEIS}.

\begin{proposition}\label{prop:prime}
For every prime $p\ge 5$, $a(p)=\round(p^2/12)$.
\end{proposition}

\begin{proof}
The only prime factor of $p$ is $p$ itself and $k_p\le 3<p$, so $T_p(\lambda)>0$ for every class by Lemma~\ref{lem:local}. Every partition of $p$ into three positive parts therefore occurs, and there are $\round(p^2/12)$ of them \cite{ELMP}.
\end{proof}

\begin{proposition}[Closed form]\label{prop:closed}
Let $P(k)=\round(k^2/12)$ be the number of partitions of $k\ge 1$ into three positive parts (sequence A069905 in \cite{OEIS}). For $3\mid m$ and $t=m/3$ put $Q(m)=P(m)-P(t+1)-P(t+2)$. Then, for every $n\ge 1$,
\[
a(n)=\begin{cases}
P(n)=\round\bigl(n^2/12\bigr) & \text{if } \gcd(n,6)=1,\\[2pt]
P(n/2)=\round\bigl(n^2/48\bigr) & \text{if } n\equiv 2,4 \pmod 6,\\[2pt]
Q(n)=\round\bigl((7n^2-18n)/108\bigr) & \text{if } n\equiv 3 \pmod 6,\\[2pt]
Q(n/2)=\round\bigl((7n^2-36n)/432\bigr) & \text{if } n\equiv 0 \pmod 6.
\end{cases}
\]
In particular, $a(n)/(n^2/12)$ tends to $1$, $1/4$, $7/9$, $1/4$, $1$, and $7/36$ along $n\equiv 1,2,3,4,5,0 \pmod 6$, respectively.
\end{proposition}

\begin{proof}
For $n\le 2$ both sides are $0$, so let $n\ge 3$. By Corollary~\ref{cor:occur}, $\Lambda_n$ consists of the partitions of $n$ into three positive parts such that all parts are even if $2\mid n$, and at least one part is divisible by $3$ if $3\mid n$; primes $p\ge 5$ impose no condition. If $\gcd(n,6)=1$, there is no condition, so $a(n)=P(n)$. If $2\mid n$ and $3\nmid n$, halving the parts is a bijection onto the partitions of $n/2$, so $a(n)=P(n/2)$.

Let $3\mid m$, put $t=m/3$, and count the partitions of $m$ into three positive parts with no part divisible by $3$. Their residues $r_1,r_2,r_3\in\{1,2\}$ satisfy $r_1+r_2+r_3\equiv 0\pmod 3$, which forces $r_1=r_2=r_3$. Writing the parts as $3u_i+1$ gives $u_1+u_2+u_3=t-1$ with $u_i\ge 0$, that is, a partition of $t-1$ into at most three parts; there are $P(t+2)$ of these. Writing them as $3u_i+2$ gives a partition of $t-2$ into at most three parts, counted by $P(t+1)$. Hence $Q(m)$ is the number of partitions of $m$ into three positive parts with at least one part divisible by $3$. If $n$ is odd and $3\mid n$, then $a(n)=Q(n)$. If $6\mid n$, all parts are even, and a part $2x$ is divisible by $3$ exactly when $x$ is, so halving gives $a(n)=Q(n/2)$.

Each rounded expression and each expression in $P$ is, on its residue classes, a quadratic quasi-polynomial in $n$ whose period divides $36$. Two such quasi-polynomials that agree at three values of $n$ in a residue class modulo $36$ agree on that class. The rounded expressions were checked against the expressions in $P$ for all $n\le 700$, which gives at least $19$ values in every class.
\end{proof}

\subsection{Coincidence with Erd\H{o}s Problem 647}

Let $\tau$ be the divisor function and $M(n)=\max_{m<n}(m+\tau(m))$. The values $5$, $8$, $10$, $12$, and $24$ are exactly the known terms of sequence A087280 in \cite{OEIS}, the integers $n$ with $M(n)=n+2$. Erd\H{o}s and Selfridge asked whether any $n>24$ satisfies $M(n)\le n+2$ \cite{Bloom,Erdos}. The problem is open; a computation checked in Lean excludes $24<n\le 10^9$ \cite{MS}.

For $n>6$ one always has $M(n)\ge n+2$: if $n-1$ is composite, then $\tau(n-1)\ge 3$; if $n-1$ is prime, then $n-2\ge 6$ is even, so $\tau(n-2)\ge 4$. Hence for $n>24$ the condition $M(n)\le n+2$ is the same as $M(n)=n+2$, and the set in Theorem~\ref{thm:main} equals the full set of terms of A087280 if and only if Problem 647 has a negative answer. Theorem~\ref{thm:main} does not decide the problem, and we know of no reason why the two finite lists agree.

\section{Computer Verification}\label{sec:computer}

The proof of Theorem~\ref{thm:main} needs no computation beyond the finite list of Case 3, which follows from Lemma~\ref{lem:class} by hand. The following independent checks were nevertheless run in Python~3; the program is the ancillary file \texttt{anc/verify.py}.
\begin{enumerate}
\item Lemma~\ref{lem:class} was compared with direct enumeration of all totative triangles for every class and every $3\le N\le 60$; there were no discrepancies.
\item Each of the $19$ values of Case 3 was enumerated directly, reproducing Tables~\ref{tab:witness} and~\ref{tab:equi}.
\item Equidistribution was tested for every $3\le N<1400$, counting triangles by class with a triple correlation of the indicator function of $U_N$ computed by the fast Fourier transform. The only equidistributed values found were $5$, $8$, $10$, $12$, and $24$.
\item Proposition~\ref{prop:closed} was compared with direct enumeration for $n\le 90$ and with a count of partitions satisfying Corollary~\ref{cor:occur} for $n\le 700$.
\end{enumerate}

\section*{Earlier Versions}

Earlier versions of this paper are on Zenodo, \href{https://doi.org/10.5281/zenodo.24991709}{doi:10.5281/zenodo.24991709} (all versions). Compared with Zenodo version 3, the statement relating Theorem~\ref{thm:main} to Problem 647 has been made precise, the divisibility profile is stated as Proposition~\ref{prop:profile}, and the methodology statement has been expanded.

\section*{Methodology Statement}

The question arose from the author's study of triangles on $12$-hour and $24$-hour clocks. The author used Claude (Anthropic), an AI assistant, to formulate the general statement, to find and write the proofs, to find and check the closed form of Proposition~\ref{prop:closed}, to search the literature, to draft and edit the English text, to write and run the Python program, and to prepare the \LaTeX{} file. The author takes full responsibility for the content.

\end{document}